\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Few surrounding loops in the critical planar random-cluster model},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, one-arm probability, nesting, critical phenomena}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\p}{\pi_1}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Few surrounding loops in the critical\\planar random-cluster model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25133735}}
\begin{document}
\maketitle
\begin{abstract}
For critical FK percolation on the square lattice with $1\le q\le4$, we bound the probability of exactly $k$ loops surrounding an inner square inside a larger square. For fixed $k$ the bound costs at most a degree-$k$ polynomial in the logarithm of the scale ratio times the one-arm probability. We keep track of the dependence on $k$ and sum the bounds. If the nesting exponents exist along a sequence of positive weights tending to zero, then the one-arm exponent exists and equals their limit. For each sufficiently small weight the gap between the exponents is bounded by a constant times the weight. The comparison uses only discrete estimates.
\end{abstract}

\section{The comparison}

An open path from an inner square to an outer boundary excludes every separating FK loop between them. What is the cost of allowing one such loop? Its closest approach to the inner square can lie on any of a logarithmic number of scales. Once that scale is specified, there must be a long connection on either side of it whenever the corresponding gap of scales is large. The connections may be primal or dual. At criticality they have comparable probabilities, and their combined cost can be compared to that of a single arm.

Write $\phi$ for the infinite-volume random-cluster law on $\Z^2$ with cluster weight $1\le q\le4$ and edge parameter $\sqrt q/(1+\sqrt q)$. For $s>0$ set $\Lambda_s=[-s,s]^2$, and for integers $1\le r<R$ let
\[
 \p(r,R)=\phi(\Lambda_r\longleftrightarrow\partial\Lambda_R),
 \qquad m=\lfloor\log_2(R/r)\rfloor .
\]
Connections use open primal edges unless otherwise specified. We use vertices of the indicated sets for lattice events. In the medial loop representation, separate the two passages at each medial vertex by a small local rounding consistent with the open primal or dual edge. Let $N=N(r,R)$ count the loops contained in $\Lambda_R$ whose bounded complementary component contains the entire closed square $\Lambda_r$. Put $A_w(r,R)=\E_\phi[w^N]$, with $0^0=1$.

\begin{theorem}\label{thm:main}
There is a constant $C=C(q)\ge1$ such that for all $r,R$ as above and integers $k\ge0$,
\begin{equation}\label{eq:coeff}
 \phi(N=k)\ \le\ \binom{m+k}{k} C^{k+1}\p(r,R).
\end{equation}
For $0\le w<1/C$,
\begin{equation}\label{eq:weight}
 \p(r,R)\ \le\ \phi(N=0)\ \le\ A_w(r,R)\
 \le\ C(1-Cw)^{-m-1}\p(r,R).
\end{equation}
The two lower bounds hold for every $w\ge0$.
\end{theorem}

\begin{corollary}\label{cor:limit}
Suppose $w_n>0$ tends to zero and, for each fixed $n$, there is a real $g_n$ such that
\[
 A_{w_n}(r,R)=(r/R)^{g_n+o(1)}
 \quad\text{as }R/r\longrightarrow\infty
\]
uniformly in $r\ge1$. Then $\p(r,R)=(r/R)^{\xi+o(1)}$ with the same uniformity, where $\xi=\lim_n g_n$. We have $\xi\ge g_n$ for every $n$, and
\[
 0\le \xi-g_n\le\log_2\!\left(\frac{1}{1-Cw_n}\right)
 \qquad (Cw_n<1).
\]
The statement also holds at a single fixed inner radius with both asymptotics restricted to that radius. At $r=1$ the one-arm exponent is also that for a connection from the origin.
\end{corollary}

\begin{proof}
Set $L=\log(R/r)$. The lower and upper limits of $-\log\p(r,R)/L$ are both at least $g_n$ for every $n$. By \eqref{eq:weight} and $m+1\le L/\log 2+1$, both are at most $g_n-\log_2(1-Cw_n)$ for each sufficiently small weight. These intervals shrink to a common point. This argument takes the scale limit for each weight separately. Finally, by positive association we can intersect the arm from $\Lambda_1$ with the event that all edges in $\Lambda_1$ are open at a fixed multiplicative cost. The latter event has positive probability by finite energy.
\end{proof}

\paragraph{Relation to earlier work.}
The comparison at zero weight uses the familiar relation between the absence of separating loops and the existence of a primal or dual arm. See, for example, Chen et al.\ \cite[Section 2.4 and Proposition 3.5]{Chen} for $q=4$ and \cite[(16.1)]{FK} for $q=1$. The OpenAI manuscripts \cite{FK,NOM} address related nesting and arm questions. In particular \cite[(5.6) and Lemma 5.4]{NOM} states fixed-inner-scale nesting asymptotics and a one-arm estimate for $1\le q<4$ in its conventions. We use neither assertion. Our concern here is the finite-scale bound on each coefficient and the resulting uniform comparison for small weights. We do not compute an exponent or assume a scaling limit.

\section{An arm estimate with the exterior fixed}

We recall the inputs. At the critical point in this range of $q$, the plane law is unique and self-dual up to translation, and almost surely there is no infinite primal or dual cluster. We use the domain Markov property, comparison in boundary conditions and positive association \cite[Section 2.2 and Theorems 2 and 3]{DST}. We use two consequences of the planar crossing estimates \cite[Theorem 2.1, (2.4) and Proposition 2.3]{DM}. First, open circuits around the origin in fixed-ratio square annuli have probability bounded below at all sufficiently large scales. Second, for fixed $K$ there is $c_K>0$ such that $\p(x,y)\ge c_K$ for $x\le y\le Kx$, and for integer radii
\begin{equation}\label{eq:qm}
 \p(x,z)\ge c\,\p(x,y)\p(y,z),\qquad 1\le x\le y\le z,
\end{equation}
where $\p(x,x)=1$. Finite energy covers bounded exceptional scales. 

For integers $b\ge1024a$ and $a\ge1$, let $D(a,b)$ consist of the edges with midpoint at sup-norm between $a$ and $b$. Use this same set of midpoints for the dual lattice. Let $X(a,b)$ be the event that on one of these lattices an open path has a vertex in $\Lambda_{8a}$ and one outside $\Lambda_{b/8}$, with all its vertices at radii between $6a$ and $b/6$. A dual edge is open when the primal edge crossing it is closed. Thus $X(a,b)$ is determined by $D(a,b)$. A path from $\Lambda_{a+1}$ to outside $\Lambda_{b-1}$ supplies a witness by taking the portion between its last visit to $\Lambda_{8a}$ before its first exit from $\Lambda_{b/8}$ and that exit.

\begin{lemma}\label{lem:arm}
For a constant $B=B(q)$,
\[
 \phi\big(X(a,b)\mid \omega_{D(a,b)^c}\big)\le B\p(a,b)
 \quad\text{almost surely}.
\]
\end{lemma}

\begin{proof}
Work first on the primal lattice, and denote the primal part of $X$ by $Y$. In the unconditioned plane ask for open circuits surrounding the origin in each of the collars of radii $[2a,4a]$ and $[b/4,b/2]$. Their joint existence event $F$ has probability at least $c_0>0$ by the circuit bounds and positive association. We may assume $a$ is sufficiently large for this argument. Alternatively, for bounded $a$ the inner collar contains a deterministic square circuit whose edges can all be opened at bounded cost.

On $F$ select the innermost such circuit of the inner collar and the outermost of the outer collar. Fix their values $\gamma_1,\gamma_2$. Let $U$ be the edges between these circuits, excluding the circuits themselves. The selection is measurable off $U$. Indeed one can test the inner choice from its inside and the outer choice from its outside. If another surrounding circuit crosses the proposed inner choice and enters its interior, its interior arcs together with the proposed circuit give a smaller surrounding circuit by following the boundary of the common interior containing the origin. The exterior argument uses the outer boundary of the union. This also handles shared arcs by taking the simple surrounding boundary.

The conditional law in $U$ wires the vertices of each circuit together, separately for the two circuits. This follows from the domain Markov property, since the circuits are open and there is no path off $U$ joining them. For any fixed pair of these shapes, $Y$ is measurable in $U$ by the margins in its definition. Starting instead from any configuration off $D(a,b)$, reveal also the edges of $D(a,b)\setminus U$ without imposing the circuit event. The resulting boundary partition of $U$ can only refine the two separate wirings, again by separation. Thus the conditional probability of $Y$ given the exterior of $D(a,b)$ is at most the plane probability of $Y$ given this circuit choice. Averaging the latter over the choices on $F$ gives an upper bound
\[
 \phi(Y\mid F)\le c_0^{-1}\phi(Y).
\]

The identical argument applies in the dual plane law. In fact conditioning on primal edges outside $D(a,b)$ is exactly conditioning on the corresponding dual edges, and by plane duality their full law is a translate of $\phi$. The collars have ample room for the half-unit translation, including at bounded scales. For either lattice the unconditioned arm probability in the last display is bounded by $\p(16a,\lfloor b/16\rfloor)$ after translation. Applying \eqref{eq:qm} and the fixed-ratio bounds at both ends and summing proves the lemma.
\end{proof}

\section{Counting the possible scales}

Here are the planar facts we need. Each smoothed loop has one adjacent cluster on either side, one primal and one dual. This follows by tracing the edges of the medial lattice. Consecutive vertices on a given bank of the trace are identical or joined by an open edge of that bank. Every point of the trace is within sup-distance one of a vertex on each bank. Conversely the boundary components of a cluster thickened up to the interfaces consist of its outer loop and the loops around its holes. Indeed, filling the cells between each vertex and the adjacent medial segments, with strips along its open edges, gives a connected region with precisely these boundary curves. The rounding can be chosen inside arbitrarily small neighborhoods of edge midpoints.

Almost surely all these regions are bounded, by finiteness of both kinds of clusters. There are surrounding loops arbitrarily far out. For instance, one can take the outer boundary of the cluster at the origin and then repeatedly take the outer boundary of the cluster on the exterior bank. This gives strictly nested loops, only finitely many of which can meet a given compact set by local finiteness.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
An arm from $\Lambda_r$ to $\partial\Lambda_R$ cannot cross a medial loop, and its endpoint cannot be in the interior of a loop contained in $\Lambda_R$. This proves the first lower bound. The second follows from $w^N\ge\mathbf 1_{\{N=0\}}$.

Suppose $N=k$. List the counted loops $\ell_1,\ldots,\ell_k$ from the inside out. They are the first $k$ loops surrounding $\Lambda_r$, since containment in the outer square is inherited by inner loops. Include also the next surrounding loop $\ell_{k+1}$, which leaves $\Lambda_R$. For $1\le i\le k$ define
\[
 j_i=\max\{j\in\Z_{\ge0}:\ell_i\text{ surrounds }\Lambda_{2^jr}\}.
\]
Then $0\le j_1\le\cdots\le j_k\le m$. Form $k+1$ pairs $(a_i,b_i)$, $0\le i\le k$, by setting
\[
 a_0=r,\qquad b_i=2^{j_{i+1}}r\quad (0\le i<k),\qquad
 a_{i+1}=2b_i\quad(0\le i<k),\qquad b_k=R.
\]
For $k=0$ there is just $(r,R)$. Keep the indices $i$ for which $b_i\ge1024a_i$. This discards, in particular, pairs with equal or reversed endpoints.

For each retained index the cluster on the inner bank of $\ell_{i+1}$ reaches outside $\Lambda_{b_i-1}$. Indeed the loop surrounds $\Lambda_{b_i}$ or, for $i=k$, leaves $\Lambda_R$. If $i\ge1$ this cluster is also on the outer bank of $\ell_i$. Otherwise the outer boundary of the cluster on that bank would be an intervening surrounding loop. By maximality of $j_i$, the loop $\ell_i$ meets $\Lambda_{a_i}$, so the common cluster meets $\Lambda_{a_i+1}$. For $i=0$ the cluster on the inner bank of the first loop comes within distance one of $\Lambda_r$. If it did not, the connected square would be in a hole of the thickened cluster and an earlier loop would surround it. This argument also treats $k=0$. We have proved that every retained index forces $X(a_i,b_i)$.

Now fix the tuple of indices $j_1,\ldots,j_k$. The retained midpoint sets $D(a_i,b_i)$ are disjoint, since the $b_i$ are nondecreasing and $a_{i+1}=2b_i$. Apply Lemma~\ref{lem:arm} successively, each time keeping the other arm events measurable in the exterior. We condition only on deterministic edge sets. If $I$ denotes the retained indices, this gives
\[
 \phi\left(\bigcap_{i\in I} X(a_i,b_i)\right)
 \le B^{|I|}\prod_{i\in I}\p(a_i,b_i).
\]

To relate the product to $\p(r,R)$, fill the gaps between the retained intervals in $[r,R]$, including the ends. The sum of the base-two logarithms of the gap ratios is
\[
 \log_2(R/r)-\sum_{i\in I}\log_2(b_i/a_i)
 =k+\sum_{i\notin I}\log_2(b_i/a_i)
 \le k+10(k+1).
\]
Subdivide the gaps at successive doublings, using at most $k+10(k+1)+|I|+1$ pieces. Each piece has one-arm probability bounded below by a fixed constant. Chaining \eqref{eq:qm} across the resulting partition bounds the preceding display for the intersection by $C^{k+1}\p(r,R)$, also when $I$ is empty.

There are $\binom{m+k}{k}$ weakly increasing tuples. Summation proves \eqref{eq:coeff}. For $Cw<1$ the generating series $\sum_{k\ge0}\binom{m+k}{k}(Cw)^k=(1-Cw)^{-m-1}$ then gives \eqref{eq:weight}.
\end{proof}

\end{document}